\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=1.06in,top=1.02in,bottom=1in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{microtype,needspace,fancyhdr,titlesec,xcolor}
\usepackage{accsupp}

\usepackage[unicode,bookmarksopen=false]{hyperref}
\input{glyphtounicode}
\definecolor{ink}{HTML}{173954}
\definecolor{link}{HTML}{105F68}
\definecolor{slate}{HTML}{475D70}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Complete convergence for the nonlinear q-voter model in dimensions at least three},
pdfauthor={Joshua Wicoff},
pdfsubject={Proposed proof of Cox and Perkins Conjecture 1.5 for d at least 3 and Conjecture 3.5},
pdfkeywords={q-voter model, complete convergence, cancellative systems, coexistence, Cox, Perkins}}
\fancypagestyle{first}{\fancyhead{}}

\titleformat{\section}{\color{ink}\Large\bfseries}{\thesection.}{0.48em}{}
\titleformat{\subsection}{\color{ink}\large\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt}{4pt}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{link}INTERACTING PARTICLE SYSTEMS \enspace / \enspace PROPOSED PROOF}\par
\vspace{4pt}
\noindent{\fontsize{19}{23}\selectfont\bfseries\color{ink}\raggedright
Complete convergence for the nonlinear\\
q-voter model in dimensions at least three\par}
\vspace{6pt}
\noindent{\large\bfseries Joshua Wicoff}\quad
{\small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\enspace\textperiodcentered\enspace
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}\par
\noindent{\color{link}\rule{\linewidth}{0.7pt}}\par

{\small\noindent\textbf{Abstract.} We propose a proof of the complete convergence conjecture of Cox and Perkins for the nonlinear \(q\)-voter model in every dimension \(d\ge 3\), for all \(0<q<1\) and every neighborhood allowed by their Conjecture 1.5. From any initial state the limiting law is a mixture of the two absorbing states and a unique coexistence law. The coexistence weight is positive for every nonconstant start. We also give a cancellative representation addressing Conjecture 3.5 in full. A comparison with a nonnegative linear process yields survival and local return from one occupied site. The comparison depends on a return probability of the neighborhood walk. We bound this probability uniformly by exploiting the integer matrix of the offsets. A separate sampling formula gives a cancellative representation. We then use finite-set parity tests to identify the limit from arbitrary initial states.\par}

\medskip\noindent\textbf{Scope and prior work.} The \href{https://personal.math.ubc.ca/~perkins/qvoter.pdf}{2025 paper of Cox and Perkins} [1, Theorem 1.1] establishes complete convergence for \(q\) sufficiently close to one in dimensions two through four under a neighborhood size restriction. Here the restriction to values near one and the size bound are removed in dimensions at least three. The two-dimensional convergence question remains outside this proof. Section 7 adapts ideas from Handjani's analysis of the threshold model [6] to prove the escape estimate used here directly.

\needspace{4\baselineskip}\section{Statements}

Write \(\Lambda =\mathbb{Z} ^{d}\). A configuration \(\eta\) is a function from \(\Lambda\) to \(\{0,1\}\), identified when convenient with its set of ones. For a finite nonempty \(N\subset \Lambda\) excluding zero, put \(n=|N|\). The dynamics flip the bit at \(x\) at rate

\[
c_q(x,\eta)=\left(\frac{1}{n}\sum_{v\in N}
 {\bf1}_{\{\eta(x+v)\ne\eta(x)\}}\right)^q .
\]

For \(q=0\) set \(0^{0}=0\) here. Let \(P\) be the walk kernel uniform on \(N\), so \(Pf(x)\) averages \(f(x+v)\). Write \(\mathbf{0}\) and \(\mathbf{1}\) for the constant configurations. Let \(\beta _{i}(\eta )\) be the probability of ever reaching constant \(i\), including time zero, and put \(\beta_{\infty}=1- \beta _{0}- \beta _{1}\). The two hitting events are disjoint. A law coexists if it gives probability one to infinitely many sites of each type.

\needspace{4\baselineskip}\noindent \textbf{Theorem 1.} Suppose \(d\ge 3\), \(0<q<1\), \(N=- N\), the integer span of \(N\) is \(\Lambda\), and

\[
\frac1n\sum_{v\in N}vv^{\mathsf T}=\sigma^2 I_d,\qquad \sigma^2>0.
\tag{1}
\]

There is a translation-invariant, complement-symmetric stationary law \(\nu\) of density 1/2 which coexists. From every configuration \(\eta\) the law at time \(t\) converges weakly in the product topology as follows.

\[
{\cal L}_\eta(\xi_t)\ \Longrightarrow\
\beta_0(\eta)\delta_{\mathbf 0}+\beta_\infty(\eta)\nu+
\beta_1(\eta)\delta_{\mathbf 1}.
\tag{2}
\]

The middle weight is positive at every nonconstant start. Every stationary law with coexistence equals \(\nu\), without a translation-invariance assumption on that competitor. For random starts integrate the weights against the initial law.

\needspace{4\baselineskip}\noindent \textbf{Theorem 2.} For any \(d\ge 1\) and finite \(N\subset \Lambda\) excluding zero with \(n\ge 2\), the dynamics are cancellative in the sense of [1, (3.1)] for every \(0\le q\le 1\). Neither symmetry, generation nor (1) is needed here.

Theorem 1 addresses the \(d\ge 3\) part of [1, Conjecture 1.5]. Theorem 2 addresses [1, Conjecture 3.5]. No convergence conclusion in dimensions one or two or at the endpoints is asserted. Section 7 proves ordinary-time escape directly for the dual (4). Section 9 proves the convergence implication used here with the quantifiers of [2, Proposition 4.1].

\needspace{4\baselineskip}\section{Sampling and parity}

For \(0<q<1\) let \(M\) have the Sibuya distribution [7, equation (1)] with probabilities

\[
w_m=(-1)^{m+1}\binom{q}{m},\qquad m\ge1,\qquad
{\mathbb E}z^M=1-(1-z)^q\quad(0\le z\le1).
\tag{3}
\]

The product formula gives positivity. The binomial series and monotone convergence at one give the generating function and normalization. Sample \(M\) offsets independently with replacement from \(P\), and write \(D\) for their set of distinct values. At \(q=1\) take one sample. At \(q=0\) take \(D=N\) directly. If \(H\subset N\) is the set of disagreements with the center, then

\[
{\mathbb P}(D\cap H\ne\varnothing)=(|H|/n)^q .
\]

Use independent rate-two clocks at the sites. At each mark take a fresh \(D\) and retain its members independently with probability 1/2 to form \(S\). Use the parent set \(C=S\) for odd \(|S|\) and \(C=S\cup \{0\}\) otherwise. Replace the bit at \(x\) by the sum modulo two of the bits at \(x+C\). The change of that bit is \(|S\cap H|\) modulo two. Conditional on \(D\) this is fair if \(D\) meets \(H\) and zero otherwise. Hence the flip rate is exactly the stated one. The map preserves both constants and commutes with complementation since \(|C|\) is odd.

For clarity, in the notation of the cancellative rate formula remove marks with \(S\) empty. For any nonempty fixed \(S\subset N\) of size \(j\) its rate is \(\alpha _{j}\) below, independent of which \(S\) of this size was specified. Use \(\kappa\) for the total remaining rate and \(\pi\) for the normalized law of \(C\) to avoid confusion with the hitting probabilities.

\[
\begin{aligned}
\alpha_j&=2\,{\mathbb E}\!\left[2^{-|D|}{\bf1}_{\{S\subseteq D\}}\right],
\kappa=2(1-{\mathbb E}2^{-|D|}),\\
c_q(x,\eta)&=\frac{\kappa}{2}
\left[1-(2\eta(x)-1)\sum_C\pi(C)
\prod_{v\in C}(2\eta(x+v)-1)\right].
\end{aligned}
\]

Indeed the product is the new sign for an odd parent set. The law is supported on subsets of \(N\cup \{0\}\), gives no mass to \(\varnothing\) or \(\{0\}\), and has bounded support size. This proves Theorem 2. For \(0<q<1\) there is positive probability of \(D=N\), so every nonempty \(S\) occurs. In particular all singleton jumps and the parents \(\{0,v,w\}\) for distinct neighbors occur.

For a finite test A set \(I(\eta ,A)=1\) if \(|\eta \cap A|\) is odd and 0 otherwise. Across a mark at \(x\) in the current test set \(B\) the backward update of \(B\) is

\[
 B\longmapsto (B\setminus\{x\})\mathbin{\triangle}(x+C).
\tag{4}
\]

Marks at other sites have no effect. The triangle denotes symmetric difference. This is the parity-preserving annihilating dual \(Y\). Its empty state is absorbing. Equal incoming bits cancel. From a finite test the exploration is finite almost surely. Even counting paths without cancellation, the expected number of paths through \(j\) successive marks by time \(t\) is at most \(|A|\)[\(2(n+1)t\)]\(^{j}/j\)! by ordered Poisson times and at most \(n+1\) choices at a mark. This bound includes repeated visits to a site, since ordered distinct times are counted by Poisson factorial moments. The bound tends to zero, and branching is finite. The same finite-range path bound gives well-defined spin dynamics, continuity of finite-time cylinder expectations in the initial configuration, and finite spread from a finite set at every bounded time. For forward spread one can use the same path count with the at most \(n+1\) possible dependent centers at each step.

Reading independent clocks on the last \(T\) time units in reverse order gives, with \(Y\) started at A independently of the forward process through \(v,\)

\[
{\mathbb E}_\eta I(\xi_{v+T},A)
={\mathbb E}_\eta I(\xi_v,Y_T^A).
\tag{5}
\]

We use different graphical constructions for parity and for monotone comparisons. They agree in law by the rates. In particular independent rate-one upward and downward proposals at each site with independent uniform marks, accepted at the appropriate flip rate, preserve inclusion because upward rates increase and downward rates decrease with the occupied neighbor fraction. All subsequent comparisons refer to the hypotheses of Theorem 1.

\needspace{4\baselineskip}\section{The return bound}

Let \(p\) be the probability of returning to the origin at a positive step for \(P\). We prove

\[
G=\sum_{j\ge0}P^j(0,0)\le \frac{32}{21},
\qquad p=1-\frac1G\le \frac{11}{32}.
\tag{6}
\]

The second identity follows by restarting upon return. Write \(n=2k\) and choose one vector \(v_{i}\) from each opposite pair. Let \(V\) be the matrix of these columns. Write \(F(t)\) for the rate-one continuous-time return probability. For independent uniform angles on the torus, using \(\theta\) for a vector of angles and \(U\) for one angle in radians, put

\[
h(s)={\mathbb E}e^{-s(1-\cos U)},\qquad
F(ku)={\mathbb E}_\theta
 \exp\left[-u\sum_{i=1}^k(1-\cos(v_i\cdot\theta))\right].
\tag{7}
\]

The formula is Fourier inversion. Integrating the Poisson series gives \(G=\int_0^\infty F(t)dt\). Real-linearly independent integer vectors give independent uniform angles modulo \(2\pi\), since every nonconstant joint Fourier coefficient vanishes.

\needspace{4\baselineskip}\subsection{3.1. Geometry and independent triples}

By (1), \(VV^{T}=SI\) for a positive integer \(S\). If \(S=1\) each row has one nonzero entry \(\pm 1\) and the rows use distinct columns. No column vanishes, so this is the ordinary coordinate walk. Its uniform weights are the average of weights supported equally on coordinate triples. Convexity of the exponential in (7) bounds \(G\) by the simple cubic Green value \(G_{3}=\int_0^\infty h(t/3)^{3}dt\). Section 3.4 gives \(G_{3}<32/21\).

Otherwise reduce modulo a prime dividing \(S\). The rows remain independent since \(V\) maps \(\mathbb{Z} ^{k}\) onto \(\mathbb{Z} ^{d}\). They are mutually orthogonal, including to themselves. If all but \(b\) columns lie in a real subspace of dimension \(j\), that submatrix has rank at most \(j\) over the prime field by vanishing minors. Its left kernel has dimension at least \(d- j\). Multiplying those row combinations by \(V\) gives a totally isotropic subspace of dimension at least \(d- j\) supported in the other \(b\) coordinates. It lies inside its orthogonal complement for the nondegenerate ordinary dot product, even in characteristic two. Hence \(b\ge 2(d- j)\). Taking \(j=0,1,2\) gives \(k\ge 2d\), at least four columns off any line and at least two off any plane.

For the remainder of Section 3 let \(A=(k- 2)/2\ge 2\). If no line contains more than A columns, the all-ones weight vector is a convex combination of weights \(A,A,2\) on ordered independent triples, zero elsewhere. Indeed for any linear functional scan its coefficients in decreasing order and assign the three weights to the first three successive independent columns. In every nonempty prefix the cumulative weight is A, \(2A\) or \(k\) according to whether its rank is 1, 2 or at least 3. This dominates the prefix length by the line and plane bounds. Total weights agree. Summation by parts shows that this assignment scores at least as highly as the all-ones vector, proving the claim by separation. Convexity in (7) gives

\[
 F(ku)\le h(Au)^2h(2u).
\tag{8}
\]

For \(k=6\) the line bound holds automatically and this gives \(G\le G_{3}\). If a line contains \(r>A\) columns, put \(b=k- r\ge 4\). Modulo that line at most \(b- 2\) other columns lie on any line, by the plane bound. Apply the same prefix argument to the \(b\) projected columns with weights \(b- 2,2\), leaving the \(r\) original line weights unchanged. The two selected angles are independent of each other and of the angle from a primitive integer generator of the line. With \(F_{r}\) the rate-one return probability for the line walk on those \(r\) opposite pairs we obtain

\[
 F(ku)\le F_r(ru)\,h((b-2)u)\,h(2u).
\tag{9}
\]

\needspace{4\baselineskip}\subsection{3.2. Two concentration estimates}

Order any \(N_{0}\) distinct lattice points by a generic linear functional. The set of choices giving a specified sum of \(j\) points is an antichain in a product of \(j\) chains of length \(N_{0}\). Each such product decomposes into saturated chains whose endpoints have ranks summing to the maximal rank. To see the induction, cross each chain with the new factor. In the resulting rectangle take the bottom row followed by the remainder of the right edge, then repeat on the smaller rectangle. Each chain passes through a central rank. Consequently the largest atom for the sum of \(j\) independent uniform choices is bounded by the central coefficient of the normalized polynomial

\[
\frac{(1+z+\cdots+z^{N_0-1})^j}{N_0^j}.
\]

For even \(N_{0}=2r\) the unnormalized central coefficient at \(j=3\) is

\[
\binom{3r}{2}-3\binom{r}{2}=3r^2.
\]

Thus every \(j\ge 3\) has largest atom at most \(3/(4N_{0})\) by convolution. We will use this also with \(N_{0}=2k\) for the full walk.

For \(N_{0}=2r\ge 6\) a second bound for \(j\ge 2\) is \(2/(N_{0}\sqrt{j+1})\). At \(j=2,3\) use \(1/N_{0}\). At \(j\ge 4\), Fourier inversion of the central coefficient bounds the normalized coefficient by

\[
\frac2\pi\int_0^{\pi/2}
\left|\frac{\sin(N_0x)}{N_0\sin x}\right|^j dx
\le \frac1{N_0}
\left(\frac{\sqrt{6/\pi}}{\sqrt{1-N_0^{-2}}\sqrt j}
+\frac{2^{1-j}}{j-1}\right)
\le\frac{2}{N_0\sqrt{j+1}} .
\tag{10}
\]

On [\(0,\pi /N_{0}\)] the sine product bounds the ratio by \(\exp (- (N_{0}^{2}- 1)x^{2}/6)\). In fact each factor \((1- N_{0}^{2}a)/(1- a)\), with \(a=x^{2}/(\pi ^{2}i^{2})\), is at most \(\exp (- (N_{0}^{2}- 1)a)\). On the rest use \(\pi /(2N_{0}x)\). These give the two integrals in (10). In the last comparison multiply by \(\sqrt{j+1}\) and bound the decreasing terms at \(j=4\), \(N_{0}=6\).

With \(J\) Poisson of mean \(s\), the one-jump return is zero. Cauchy--Schwarz on \(J\ge 2\), using the sum of the Poisson weights divided by \(J+1\) on that event, gives

\[
\begin{aligned}
\sqrt{s}\,F_r(s)
&\le \sqrt{s}\,e^{-s}
+\frac1r\sqrt{[1-(1+s)e^{-s}][1-(1+s+s^2/2)e^{-s}]}\\
&\le \frac1r+\sqrt{s}\,e^{-s}
  \left[1-\frac{(1+s/2)^2}{r\sqrt{s}}\right]_+ .
\end{aligned}
\tag{11}
\]

The second step is the arithmetic-geometric mean inequality. The subtracted ratio increases for \(s\ge 3/2\), while \(\sqrt{s}\exp (- s)\) decreases. Thus for \(s\ge r/2\) and \(r\ge 3,\)

\[
\sqrt{s}\,F_r(s)\le
\begin{cases}
0.380 & r=3,\\
0.308 & r=4,\\
0.59/\sqrt r & r\ge5 .
\end{cases}
\tag{12}
\]

For \(r=3,4\) insert \(s=r/2\) in the last line of (11). For \(r\ge 5\) the ratio at \(r/2\) is \((1+r/4)^{2}/(r\sqrt{r/2})\), minimized over positive \(r\) at 12, where it exceeds 0.54. After multiplication by \(\sqrt{r}\) the bound is at most \(1/\sqrt{5}+0.46(5/\sqrt{2})\exp (- 5/2)<0.59\). The exponential comparisons here follow by lower Taylor sums for \(\exp\) through degree eight. All terminating decimals in the estimates denote rationals.

\needspace{4\baselineskip}\subsection{3.3. The heat integral for \texorpdfstring{\(k\ge 7\)}{k at least 7}}

For \(s\ge 1\) we first prove

\[
 w(s)=\sqrt{s}\,h(s)\le D(s)=\frac25\left(1+\frac1{4s}\right).
\tag{13}
\]

Expand the angle integral and differentiate to obtain the identities below.

\[
h(s)=e^{-s}\sum_{j=0}^\infty\frac{(s^2/4)^j}{(j!)^2},
\qquad {\cal L}w=w''+2w'+\frac{w}{4s^2}=0.
\]

At one the derivative of the series before multiplication by \(\exp (- s)\) is strictly less than half the series there, by comparing term \(j+1\) after differentiation with term \(j\). Thus \(w'(1)<0\). Every stationary point would have negative second derivative, so \(w\) decreases on [\(1,\infty )\).

At the five arguments 1, 7/5, 9/5, 11/5, 5/2 the respective upper bounds 0.467, 0.455, 0.444, 0.435, 0.430 follow by substituting \(x=s^{2}/4\) into the following expression and squaring to compare rational numbers.

\[
 w(s)\le\sqrt{s}\,
 \frac{\displaystyle\sum_{j=0}^6 x^j/(j!)^2+
        x^7/((7!)^2(1-x/64))}
      {\displaystyle\sum_{j=0}^{12}s^j/j!}.
\]

Each bound is below \(D\) at the next argument, appending 3. This proves (13) through 3. For \(s>3,\)

\[
{\cal L}D=\frac{2}{5s^2}\left(-\frac14+\frac{9}{16s}\right)<0 .
\]

A positive interior maximum of \(w/D\) is impossible there, since at that point \(\mathcal{L} w=D(w/D)''+(w/D)\mathcal{L} D<0\). By Gaussian rescaling of the angle integral the limit of \(w/D\) is 1/[\((2/5)\sqrt{2\pi}\)] \(<1\). The rescaled integrand is dominated by a Gaussian using \(1- \cos x\ge 2x^{2}/\pi ^{2}\) on [\(- \pi ,\pi\)]. This finishes (13).

For \(u\ge 1/2\) both (8) and (9) imply

\[
 F(ku)\le\frac{(2/5)^3}{A\sqrt2\,u^{3/2}}
 \left(1+\frac1{4Au}\right)^2
 \left(1+\frac1{8u}\right).
\tag{14}
\]

For (8) use (13). In (9) recall that \(4\le b<r+2\). If \(r=3,4\) the possible pairs \((r,b)\) are (3,4), (4,4), (4,5). The corresponding bounds of (12) are below \((2/5)\sqrt{r(b-2)}/A\). Moreover \(A\le 2(b- 2)\) in these cases, so \(1+1/(4(b- 2)u)\le (1+1/(4Au))^{2}\). If \(r\ge 5\) use

\[
\frac{0.59}{\sqrt r}\le \frac{0.32\sqrt{r(b-2)}}{A}.
\]

Indeed after multiplication by \(\sqrt{r}\) the right side increases with \(b\) up to \(r+2\), with value \(0.64\sqrt{2}r/(r+2)>0.59\) at \(b=4\). The factor \(1+1/(4(b- 2)u)\) is at most 5/4, absorbed by 0.32 in place of 0.4. This proves (14).

Put \(T=k/2\) and \(x=1/(k- 2)\). Integrate (14) using \(t=ku\) and \(z=1/(2u)\). The polynomial is \((1+xz)^{2}(1+z/4)\), averaged against \(dz/(2\sqrt{z})\) on (0,1). Thus

\[
\int_T^\infty F(t)\,dt\le B(k)=
\frac{32}{125}(1+2x)
\left(1+\frac{2x+1/4}{3}+\frac{x^2+x/2}{5}+\frac{x^2}{28}\right).
\tag{15}
\]

For the earlier interval the conditional return probabilities after zero, one, two and at least three jumps are bounded by 1, 0, \(1/(2k)\) and \(3/(8k)\) respectively by Section 3.2. Integrating those Poisson probabilities gives

\[
\int_0^T F(t)\,dt\le 1+\frac3{16}-\frac5{8k}
+e^{-T}\left[-1+\frac{5/4+T/2-T^2/8}{2k}\right].
\tag{16}
\]

At \(k=7\), (15) is below 0.447 and (16) below 1.072 using \(\exp (- 7/2)>0.030\). At \(k=8\) they are below 0.416 and 1.094 using \(\exp (- 4)>0.018\). Both exponential bounds follow from \(e<2.72\) by the Taylor series. For \(k\ge 9\) drop the negative exponential term. The sum of the remaining bound and \(B(k)\) is convex in \(x\) on [0,1/7], since it is a polynomial with nonnegative coefficients plus \(- 5x/\)[\(8(1+2x)\)]. Both endpoint values are below 1.514 by substitution. In all cases the sum is below 32/21.

\needspace{4\baselineskip}\subsection{3.4. The simple cubic input}

For completeness we bound the classical Watson integral using its exact gamma product [5, (1.1)--(1.2)]. Put \(E=\{1/24,5/24,7/24,11/24\}\). With \(\Gamma\) the gamma function,

\[
G_3=\frac{\sqrt6\,24^4}{32\pi^3\cdot385}
  \prod_{x\in E}\Gamma(1+x).
\]

The prefactor is below 2.129 by \(\pi >3.1415\) and \(\sqrt{6}<2.45\). Let \(S_{j}\) be the sum of the \(j\)-th powers of the four elements of \(E\), so \(S_{1}=1\). The convergent expansion of \(\log \Gamma (1+x)\) from Euler'\(s\) product has first term \(- \gamma _{e}x\) and alternating subsequent terms \((- 1)^{j}\zeta (j)x^{j}/j\) for \(j\ge 2\). They decrease in absolute value on \(E\). Consequently

\[
\sum_{x\in E}\log\Gamma(1+x)
\le -0.576+\frac{1.646S_2}2-\frac{1.200S_3}3
+\frac{1.084S_4}4-\frac{S_5}5+\frac{1.020S_6}6
<-0.336 .
\]

Here \(\gamma _{e}\) is Euler'\(s\) constant. The lower bound \(\gamma _{e}\ge H_{10}- \log 10- 1/20>0.576\) follows by summing the trapezoid upper bounds for the integral of \(1/x\) on successive unit intervals, with \(H_{10}\) the tenth harmonic number and \(\log 10<2.3029\) by the exponential Taylor sum through degree twelve. Use \(\zeta (2)=\pi ^{2}/6\) with \(\pi <3.142\). For \(\zeta (3)\) sum through six and add the lower integral from seven. For \(\zeta (4)\) and \(\zeta (6)\) sum through four and three respectively and add the upper integral starting at the last summed index. Finally \(\zeta (5)>1\). The strict comparison in the display uses only four rational powers in each \(S_{j}\). Dividing 2.129 by the cubic Taylor lower sum for \(\exp (0.336)\) gives less than 32/21. This completes (6).

\needspace{4\baselineskip}\section{A linear process below the spin system}

Here and below, \(p\) is the walk return probability in (6). It is positive since the walk can return in two steps. Define a nonnegative real field starting with a unit mass at zero. The following independent local clocks change only the mass \(z(x)\) at the ringing center.

\noindent\enspace\(\bullet\)\enspace At rate \(q=w_{1}\) copy the mass of a uniform neighbor.

\noindent\enspace\(\bullet\)\enspace At rate \(1- q\) replace \(z(x)\) by zero.

\noindent\enspace\(\bullet\)\enspace For \(m\ge 2\) at rate \(w_{m}\) draw \(m\) independent uniform offsets \(V_{1},\ldots ,V_{m}\) and set

\[
 z(x)\longleftarrow(1-h_m)z(x)+b_m\sum_{i=1}^{m} z(x+V_i),
 \qquad b_m=\frac1{1+mp},\qquad h_m=mpb_m .
\tag{17}
\]

The last line can use one clock of rate \(1- q\) and a conditional choice of \(m\). Repeated offsets count with multiplicity. Since \(1- h_{m}>0\), the last line never removes an occupied center. Writing \(u\) for the occupied neighbor fraction, the two support rates and the acceptance probability for the comparison are

\[
\begin{aligned}
 {\rm birth}&=\sum_{m\ge1}w_m[1-(1-u)^m]=u^q,\\
 {\rm death}&=q(1-u)+(1-q)=1-qu,\\
 {\rm acceptance}&=\frac{(1-u)^q}{1-qu}\le 1 .
\end{aligned}
\]

The last inequality is the tangent bound from concavity. Its denominator is strictly positive.

Here is a coupling valid for repeated launches. For the upper spin process let the copy and sampling marks at vacant sites produce births whenever any sampled upper neighbor is occupied. At an occupied upper site a copy from an upper zero or a reset threatens a death. Accept that death with an independent uniform mark of threshold equal to the ratio of the desired death rate to the proposal death rate, now using the upper neighbor fraction \(u\). An upper death forces loss of any lower mass there, because in the copy case the copied lower site is empty. Lower births at vacant upper sites force upper births. Thus any lower support begun inside the upper set stays inside, using the same clocks. The upper process has exactly the required rates. We need no ordering of different mass values.

For the copy set \(h_{1}=b_{1}=1\). Define

\[
\theta=\sum_{m\ge1}w_m m b_m,\qquad
\gamma=\theta-\sum_{m\ge1}w_m h_m-(1-q),\qquad
 Z_t(x)=e^{-\gamma t}z_t(x).
\]

All quantities are finite since \(mb_{m}\le 1/p\) for \(m\ge 2\). The predictable drift of \(Z\) is \(\theta (P- I)Z\), where I here denotes the identity operator. Write \(K_{t}\) for the kernel of this continuous-time walk started at zero. For a deterministic input \(f\), let \(v(f,x)\) be the sum over mark types of their rate times the mean square of the \textbf{signed change} at \(x\). Explicitly,

\[
v(f,x)=(1-q) f(x)^2+
\sum_{m\ge1}w_m\,{\mathbb E}
\left(-h_m f(x)+b_m\sum_{i=1}^m f(x+V_i)\right)^2 .
\tag{18}
\]

This is the bracket density of the compensated noise for \(Z\) on its current input. The deterministic exponential scaling has no jump term beyond scaling each linear change. The linear second-moment method and the role of signed Green correlations have antecedents in [4, Theorem 1.2.1]. We derive the estimates here, including the local estimate for a fixed finite set.

\needspace{4\baselineskip}\subsection{4.1. Integrated noise}

Let \(g(y)\) be the discrete Green function from zero and put \(a(y)=g(y)/G\). By symmetry, convolution and Poisson integration,

\[
\int_0^\infty\sum_x K_t(x)K_t(x+y)\,dt
=\int_0^\infty K_{2t}(y)\,dt=\frac{g(y)}{2\theta}.
\]

For independent uniform offsets \(V,W\), both \(Ea(V)\) and \(Ea(V- W)\) equal \(p\). Indeed the two unnormalized expressions sum the return series starting at step one and step two respectively. They agree since there is no one-step return. Both are \(G- 1\). Also \(a(0)=1\). Put

\[
\rho=\int_0^\infty\sum_x v(K_t,x)\,dt .
\]

Expanding the square for a given \(m\) and then summing the nonnegative integrated mark contributions gives

\[
\begin{aligned}
2\theta(1-p)\rho
&=(1-q)+2q(1-p)\\
&\quad+\sum_{m\ge2}w_m
 \left[h_m^2-2h_m b_m m p+
 b_m^2\{m+m(m-1)p\}\right]\\
&=(1-q)+2q(1-p)+
 \sum_{m\ge2}w_m\frac{m(1-p)}{1+mp}.
\end{aligned}
\tag{19}
\]

In the off-diagonal expectation \(V\) and \(W\) are independent even when they happen to coincide. The middle negative term in the bracket is essential. Comparing (19) with \(2\theta (1- p)\) shows that \(\rho <1\) is equivalent to

\[
{\mathbb E}\left[\frac{M(1-p)}{1+Mp}\ \middle|\ M\ge2\right]>1.
\tag{20}
\]

For \(m\ge 2\) the conditional tail is the product of \((1- q/j)\) over \(j=2,\ldots ,m- 1\), hence is at least \(1/(m- 1)\). This follows from (3) by summing the binomial coefficients up to \(m- 1\), or by taking successive differences of the product. Thus the conditional law dominates the law with weights 1/[\(m(m- 1)\)] on \(m\ge 2\). The integrand increases with \(m\) and decreases with \(p\). Substituting 11/32 for \(p\) and using partial fractions gives the lower bound

\[
\frac{21}{43}\sum_{k\ge1}
\left(\frac1k-\frac1{k+43/11}\right)
\ \ge\ \frac{21}{43}\left(\frac{25}{12}-\frac1{44}\right)
=\frac{476}{473}>1 .
\tag{21}
\]

Indeed replacing 43/11 by 4 gives the fourth harmonic number and increases the sum by at most (1/11) times the sum of 1/[\((k+3)(k+4)\)] over \(k\ge 1\). This proves the required strict inequality.

\needspace{4\baselineskip}\section{Renewal and local mass}

On bounded time intervals only finitely many sites can be reached from one seed, by the finite-range path bound or a linear-rate birth process. The row sums of the nonnegative updates are uniformly bounded. For nonnegative \(z\) the sum over \(x\) of the rates times expected absolute changes is at most a constant times the total mass, by translation invariance and the bounds on \(mb_{m}\). Each change is itself bounded by a constant times total mass. The drift of any positive integer power of total mass is therefore bounded above by a constant times that power, also under normalization. Stopping at bounded mass and bounded reached region, applying Gronwall and then removing the stops gives the finite-time moment bounds. In particular the integral of the expected sum of (18) is finite on compact time intervals. These estimates justify the following martingale isometries and removal of finite-space truncations.

Write \(M_{x}(t)\) for the compensated jump noise at \(x\). The different site martingales are orthogonal since the clocks have no simultaneous rings. Define \(f(t,x)=Ev(Z_{t},x)\), \(a_{0}(t,x)=v(K_{t},x)\), and let \(\ast\) denote space-time convolution on nonnegative times and \(\Lambda\). Variation of constants gives

\[
\begin{aligned}
 Z_t(x)&=K_t(x)+\sum_y\int_0^t K_{t-u}(x-y)\,dM_y(u),\\
 f&=a_0+f*a_0 .
\end{aligned}
\tag{22}
\]

For the second equation fix the offsets of a possible mark at \(x\). Apply its signed linear change to the first equation as a function of the output site. The deterministic term and centered integral are orthogonal, and isometry sums the squared changed kernels against the expected bracket densities at the integrator sites. Translation shifts the kernel argument by \(y\). Average over the fresh mark and sum its rates, obtaining exactly (22). Left limits in the predictable brackets do not change the time integrals.

The space-time integral of \(a_{0}\) is \(\rho <1\). Iterating (22) on a bounded time interval leaves a remainder with integral at most \(\rho ^{j}\) times the local integral of \(f\) after \(j\) iterations. Hence

\[
 f=\sum_{j\ge1}a_0^{*j},\qquad
 \int_0^\infty\sum_x f(t,x)\,dt=\frac{\rho}{1-\rho}.
\tag{23}
\]

The equality of densities suffices almost everywhere in time. Since \(P\) is doubly stochastic, total normalized mass \(W_{t}\) is a nonnegative martingale starting at one, with martingale part the sum of the site noises. By (23) it has a limit \(W\) in mean square and almost surely, with

\[
{\mathbb E}W=1,\qquad {\mathbb E}W^2=(1-\rho)^{-1},\qquad
{\mathbb P}(W>0)\ge1-\rho .
\tag{24}
\]

The last inequality is Cauchy--Schwarz. The support cannot have died on this event.

\needspace{4\baselineskip}\subsection{5.1. Fixed finite sets}

For every fixed \(u\ge 0\) and \(y\in \Lambda\), Fourier inversion gives

\[
\sup_x K_t(x)\le C(1+t)^{-d/2},\qquad
 K_t(0)\sim c\,t^{-d/2},\qquad
 \frac{K_{t-u}(y)}{K_t(0)}\longrightarrow 1
 \quad(c>0).
\]

Indeed 1 minus the real characteristic function of \(P\) vanishes only at zero on the torus by generation. It has a positive definite quadratic part there by (1), and a positive minimum outside any neighborhood of zero. Split the integral accordingly and rescale the inner part by \(\sqrt{t}\). This also handles a periodic discrete walk.

By (18), \(\sup _{x}a_{0}(t,x)\le C(1+t)^{-d}\). In the \(j\)-fold convolution at time \(t\), some time coordinate is at least \(t/j\). Choose such a coordinate in at most \(j\) ways, eliminate its time and location by the sum constraints and bound its density by \(Cj^{d}(1+t)^{-d}\). The other \(j- 1\) factors cost at most \(\rho ^{j-1}\) after integration and summation. Since the resulting series converges,

\[
 \sup_x f(t,x)\le C'(1+t)^{-d}\quad\text{for almost every }t.
\tag{25}
\]

Fix a nonempty finite \(B\), let \(V=|B|\) in this section and write \(U_{t}\) for the total of \(Z_{t}\) over \(B\) divided by \(VK_{t}(0)\). Its deterministic part in (22) converges to one. The integrand after summation and normalization on \(u\le t/2\) is bounded for large \(t\) independently of \(B\) and tends to one for each fixed \(u,y\). With the indicator of this interval included it converges in the squared norm against \(f(u,y)du\) and counting measure by (23). Thus the early integral converges in mean square to \(W- 1\). For \(u\ge t/2\), (25) absorbs the squared reciprocal of \(K_{t}(0)\). The variance of the late integral is bounded by

\[
\frac{C}{V^2}\int_0^{t/2}\|K_v*_{\rm space}{\bf1}_B\|_2^2\,dv
\le \frac{C'}{V^2}\int_0^\infty
\min\{V,V^2(1+v)^{-d/2}\}\,dv
\le C''V^{2/d-1}.
\tag{26}
\]

Use convolution contraction for the first alternative, and the sum of \(V\) translates of a kernel with squared norm \(K_{2v}(0)\) for the second. Split at \(V\) raised to \(2/d\). This is where \(d>2\) matters. Constants in the \(\limsup\) bound are independent of \(B\), while the time limit itself is for each fixed \(B\). By the triangle inequality in mean square and then Chebyshev, for each \(\delta >0,\)

\[
\limsup_{t\to\infty}{\mathbb P}\{W>0,\ Z_t|_B=0\}
\le {\mathbb P}(0<W\le\delta)+C\delta^{-2}V^{2/d-1}.
\tag{27}
\]

First let the cardinality tend to infinity, then let \(\delta\) decrease to zero.

\needspace{4\baselineskip}\section{From a successful seed to arbitrary surviving configurations}

Let \(X\) be the spin set from \(\{0\}\), let \(S\) denote survival of its ones forever, and let \(B_{r}\) be the integer points of [\(- r,r\)]\(^{d}\). With \(s_*\) denoting the survival probability, we claim

\[
s_*={\mathbb P}(S)>0,\qquad
H(r)=\limsup_{t\to\infty}{\mathbb P}(S,\ X_t\cap B_r=\varnothing)
\ \longrightarrow\ 0 \quad(r\to\infty).
\tag{28}
\]

In the coupling of Section 4, (24) proves positivity. At every integer \(j\) at which \(X\) is nonempty choose a site in it by a fixed enumeration and launch a lower unit mass there, driven by the same future marks. Let \(E\) be the event that at least one such mass has positive terminal limit. This is an event of the entire graphical construction. Conditional on its history through \(j\), on nonemptiness at \(j\) the probability of \(E\) is at least \(1- \rho\) by (24) and independence of future marks. These conditional probabilities converge almost surely to the indicator of \(E\) by martingale convergence for the increasing histories. Hence \(S\) implies \(E\) up to null sets. In particular no terminal mass is used as a stopping criterion.

On \(S\) the successful launches can be restricted to a finite list of deterministic time-site pairs at the cost of arbitrarily small probability, by exhaustion of a countable union. For each pair, being chosen for launch is measurable by that time. On a launch with \(W\) positive, a miss of the box by the true process requires a miss by the mass support. Apply (27) with the translated box and the time shift, and sum over the fixed finite list. Sending time to infinity, then the radius to infinity, and then the discarded probability to zero proves (28).

\needspace{4\baselineskip}\subsection{6.1. Visiting radius and local transmission}

On \(S\) some finite radius, \textbf{which may depend on the trajectory}, has infinitely many integer-time visits. In fact the probability of \(S\) and eventual avoidance of a given \(B_{r}\) at integer times is at most \(H(r)\) by the indicator \(\liminf\) inequality. The events decrease with \(r\). Their intersection therefore has probability zero by (28).

A spin can be copied along any prescribed finite neighbor path within one unit with probability bounded below by a positive constant depending on the path. Use the attractive proposals of Section 2. Protect the transmitting sites and reserve successive subintervals for proposals with uniform marks below \(n\) to the power \(- q\). A recipient already of the desired type needs no change. Suppress all unwanted proposals on the finitely many protected sites. This works for either color regardless of exterior spins. For a fixed box and target, the minimum over its finitely many possible starting sites is positive.

At integer visits to a fixed box, try this transmission to any fixed site, separating trial times by at least two units. With probability one, infinitely many such visits entail infinitely many successes. Indeed the probability of \(k\) finite trial times after any prescribed integer with all \(k\) attempts failing is at most \((1- c)^{k}\) by conditioning at the successive stopping times. Take a countable union over starting integers, boxes and target sites. Thus on survival of a singleton every fixed site is occupied at infinitely many integer times.

\needspace{4\baselineskip}\subsection{6.2. Uniformity after the time limit}

For any deterministic start let \(S_{1}\) be survival of the ones. In the attractive construction launch a singleton at an occupied site if possible. Upon its extinction retry at the next integer with a site available. The event of \(k\) finite launches that all fail has probability at most \((1- s_*)^{k}\) by the strong Markov property, since every previous failure is known at the next launch. On \(S_{1}\) this yields a surviving lower copy almost surely. Consequently every site is visited infinitely often there. This conclusion concerns the law of the spin system, so the change of graphical construction after (28) is legitimate.

For a fixed \(x\), now launch only at integer visits to \(x\), waiting for each lower copy to die before the next attempt. On \(S_{1}\) a successful launch occurs almost surely, and the cost of no success within the first \(k\) trials is at most \((1- s_*)^{k}\). For the first \(k\) trials only, cut off the launch times at a deterministic \(L\). On \(S_{1}\) the probability that the first success occurs within \(k\) trials but later than \(L\) tends to zero as \(L\) increases. For any one of those trials launched by \(L\), the joint probability of its survival and a miss by the true ones in \(x+B_{r}\) at \(t>L\) is at most

\[
\sup_{u\ge t-L}{\mathbb P}(S,\ X_u\cap B_r=\varnothing).
\]

This uses fresh clocks at the launch and inclusion, with no conditioning on subsequent success. Take the time \(\limsup\) first and then \(L\) to infinity for this \(x\). The resulting bound no longer depends on \(x\). For every \(k,\)

\[
\sup_x\limsup_{t\to\infty}
 {\mathbb P}_\eta(S_1,\ \xi_t\cap(x+B_r)=\varnothing)
 \le (1-s_*)^k+kH(r).
\tag{29}
\]

The left side tends to zero by taking \(k\) large, then \(r\) large. Complementation gives the identical conclusion for the zeros on their survival \(S_{0}\).

\needspace{4\baselineskip}\section{Escape of the annihilating dual}

Assume the hypotheses of Theorem 1. Thus \(d\ge 3\), \(0<q<1\), and \(N\) is a finite symmetric set of nonzero lattice offsets generating \(\mathbb{Z} ^{d}\), with uniform covariance \(\sigma ^{2}I\) for \(\sigma >0\). We prove [2, (2.7)] for the dual (4) directly.

Handjani [6, Lemmas 2.3 and 2.4, Corollary 2.5 and Proposition 2.6] uses repeated visits to a size, gamma smoothing, close pairs and separation for the threshold model. Other antecedents include [3, \S{}3.4] for nonstability and time shifts and [2, Lemmas 2.2 and 2.4] for the connection to local return. The following proof requires no escape or aperiodicity result from those papers.

\needspace{4\baselineskip}\subsection{7.1. The process and a local lower bound}

At a mark at \(x\) with retained offsets \(S\) and odd parent set \(C\) as in Section 2, the dual leaves \(B\) unchanged if \(x\) is absent. Otherwise it replaces \(B\) by

\[
(B\setminus\{x\})\triangle(x+C)
 = B\triangle\bigl(x+(C\triangle\{0\})\bigr).
\]

This toggles an even set. The map is linear for symmetric difference, since the indicator of \(x\) in \(B\) is linear modulo two. In particular the image of a finite set under common marks is the symmetric difference of the images of its singletons. Empty is absorbing. If \(S\) is nonempty the toggled set contains \(S\) translated by \(x\) and the state changes even on a collision. Thus the rate of actual jumps from a nonempty \(B\) is \(\kappa |B|\), with \(0<\kappa \le 2\) from Section 2. A specified singleton jump by \(v\in N\) has rate \(\alpha _{1}>0\) per occupied source. Leaving the source occupied and toggling any two distinct neighbors has rate \(\alpha _{2}>0\) for the specified pair. Both rates are positive because the sampling law gives \(D=N\) positive probability.

We use the process in increasing dual time. Its marks have the same law as the reversed marks in (5). On any bounded time interval of length \(H\), from one site the expected number of possible paths through \(j\) successive marks is at most [\(2(n+1)H\)]\(^{j}/j\)! by the ordered-time bound in Section 2. Paths can follow any parent, with repeated sites allowed. The probability of arbitrarily deep exploration is zero. Finite branching gives finitely many relevant marks almost surely, also for a finite union of starts. This proves nonexplosion. Moreover from one site, uniformly in that site, the probability that any descendant ever leaves its radius \(R\) box by \(H\) tends to zero as \(R\) increases. Indeed each step has bounded range and leaving requires a path of length tending to infinity. Use the \(\sup\) norm throughout.

For \(X\), the spin set from \(\{0\}\), choose \(r\) with \(H(r)\) in (28) less than \(s_*/4\). For every sufficiently large real \(t\) the probability that \(X_{t}\) meets \(B_{r}\) exceeds \(s_*/2\) by subtracting the probability of survival and a miss from \(s_*\). On a hit, select an occupied site there using a fixed order. The transmission of Section 6.1 gives a common probability \(c>0\) of occupying the origin at \(t+1\), conditional on the history through \(t\). One may prescribe successive copies along a path to the origin and protect the transmitting sites, taking a minimum over the finite box. This uses no conditioning on future survival. Now apply (5) with both the initial spin set and the test equal to \(\{0\}\). Their parity tests are origin indicators. Hence

\[
\liminf_{t\to\infty}{\mathbb P}(0\in Y_t^{\{0\}})
=\liminf_{t\to\infty}{\mathbb P}(0\in X_t)
\ \ge c s_*/2>0 .
\tag{30}
\]

\needspace{4\baselineskip}\subsection{7.2. A finite choice of lags}

Consider the chain at integer times on all finite odd sets in absolute coordinates, started at \(\{0\}\). Its one-step kernel has every entry positive. To move between two sets of the same size, put both inside a finite connected subgraph of the neighborhood graph. Edge transpositions generate all permutations there, since a transposition of endpoints can be made by swaps along their path and back. Skip swaps of equal occupancies. A remaining swap is a jump to a vacant neighbor. This allows an adjacent occupied pair to be arranged and annihilated to decrease an odd size at least three by two. It also allows a particle and two vacant neighbors to be arranged so that the two-neighbor event increases size by two. Any finite prescription has positive probability within a unit interval with no other active jumps, by the positive specified rates and the finite rates along the prescription. The empty prescription gives a positive diagonal.

There is no invariant probability for this kernel. Two distinct invariant probabilities would have a summable difference with positive and negative parts both nonzero. In applying the kernel these parts send positive mass to every state, so the \(\ell ^{1}\) norm of their difference strictly decreases, impossible for an invariant difference. Uniqueness would force any invariant probability to agree with all its translates. Every finite nonempty set has infinitely many distinct translates, making this impossible on the countable state space.

Here is the occupation argument we need for any countable stochastic kernel \(P'\). Let \(\mu\) be a starting law and form averages

\[
\mu_M=\frac1M\sum_{j=1}^{M}\mu(P')^j .
\]

If some fixed finite collection has positive \(\limsup\) mass, select a subsequence retaining positive mass there and then a diagonal subsequence converging pointwise to a nonzero measure \(\gamma\) of mass at most one. Telescoping shows that multiplying the Mth average by \(P'\) changes it by at most \(2/M\) in \(\ell ^{1}\). Fatou'\(s\) lemma in each column gives \(\gamma P'\le \gamma\). Both sides have the same finite total mass, so equality holds. Normalizing gives an invariant probability charging that collection. It follows for the absolute odd chain that the average mass of every fixed finite collection tends to zero.

Project now to shapes, identifying translates by subtracting coordinatewise minima. Translation covariance makes this a countable Markov chain. Write \(o\) for the singleton shape and

\[
 b(j)={\mathbb P}(|Y_j^{\{0\}}|=1).
\]

If the averages of \(b(j)\) had positive \(\limsup\), the preceding argument would give an invariant shape probability \(\pi '\) with \(\pi '(o)>0\). At every integer \(j\) the shape law from \(o\) would be dominated by \(\pi '/\pi '(o)\), by retaining just the \(o\) term in stationarity for \(j\) steps. Thus the diameters would be uniformly tight. For fixed \(R\), containing the origin with diameter \(\le R\) confines the absolute set to a finite collection of states. Its averaged probability tends to zero. The remaining probability is bounded by \(\pi '(\mathrm{diameter}>R)/\pi '(o)\), tending to zero with \(R\). This contradicts (30). Consequently

\[
 \frac1M\sum_{j=1}^M b(j)\longrightarrow0 .
\]

Fix an integer \(L\ge 2\) and put \(\varepsilon =L^{-2}\). There is an integer \(a\ge 1\) such that

\[
 b(ja)\le\varepsilon\qquad(1\le j<L).
\]

Indeed for fixed \(j\) the average of \(b(ja)\) over \(a=1,\ldots ,M\) is at most \(j\) times the average of \(b\) through \(jM\), by nonnegativity. The sum of these \(L- 1\) averages tends to zero. This selects the lags between grid points. The observation time itself will be an arbitrary real number.

\needspace{4\baselineskip}\subsection{7.3. A shift estimate at one exact size}

Fix any finite initial A and integer \(k\ge 1\). Put \(p_{k}(t)=P(|Y_{t}^{A}|=k)\). For each fixed finite \(H\) we claim

\[
 \lim_{t\to\infty}\sup_{0\le h\le H}
 |p_k(t+h)-p_k(t)|=0 .
\]

Sample the embedded chain of actual jumps, stopping if it reaches \(\varnothing\). At every nonempty departure state \(B\) use an independent exponential of mean one divided by \(\kappa |B|\) as the holding time. The rate statement in Section 7.1 and the exponential race at the occupied sites give this construction, since the next transition is independent of the waiting time given the current state. In particular conditional on the whole embedded sequence the holding times are independent, with rates specified by their departure states. Absorption adds no further positive-size intervals.

Enumerate the half-open holding intervals at size \(k\) in order, counting consecutive intervals separately. Fix \(m\ge 2\). Let \(U_{m}\) be the last right endpoint among the first \(m\) of these intervals that exist, or zero if none exist. Almost surely \(U_{m}\) is finite. Each interval counted has a finite jump index and finite end time, even if the chain never again visits \(k\). If at time \(t\) the size is \(k\) and fewer than \(m\) such intervals have ended, its current interval is among these first \(m\). This contributes at most \(P(U_{m}>t)\).

For the contribution after \(m\) have ended, first condition on the embedded sequence. If it contains fewer than \(m\) such intervals the contribution is zero. Otherwise also condition on every holding time except the first \(m\) at size \(k\). Their sum \(G\) has density

\[
 f_m(u)=\frac{\lambda^m u^{m-1}e^{-\lambda u}}{(m-1)!}
 {\bf1}_{\{u>0\}},\qquad \lambda=\kappa k ,
\]

by convolution. The end of the mth selected interval is \(V+G\), where \(V\) is the known sum of all unselected durations before that end. The event of size \(k\) at \(t\) with at least \(m\) completed intervals has indicator \(g(t- G)\). Here \(g(v)\) vanishes for \(v<V\), and for \(v\ge V\) it tests size \(k\) at elapsed time \(v- V\) on the known path after that end, including possible absorption. Thus \(0\le g\le 1\) and \(g\) is fixed under the conditioning. In particular we have not conditioned the gamma law on completing by \(t\).

Changing \(t\) to \(t+h\) shifts the density in this conditional integral. The absolute change is at most

\[
 \int_{\mathbb R}|f_m(u+h)-f_m(u)|\,du
 \le h\int_{\mathbb R}|f'_m(u)|\,du
 =2h\|f_m\|_\infty\qquad(h\ge0),
\]

by absolute continuity and unimodality. To see that the height tends to zero, put \(r=m- 1\). At \(u=(r+v)/\lambda\) for \(0\le v\le \sqrt{r}\) the \(\log\) ratio to its value at the mode \(r/\lambda\) is \(r\log (1+v/r)- v\ge - v^{2}/(2r)\ge - 1/2\). The first inequality follows by differentiating \(\log (1+x)- x+x^{2}/2\) for \(x\ge 0\). Integrating over that interval gives

\[
 \|f_m\|_\infty\le \lambda\sqrt{e/r}.
\]

Removing the conditioning and including the two possible early contributions therefore gives

\[
 \sup_{0\le h\le H}|p_k(t+h)-p_k(t)|
 \le 2{\mathbb P}(U_m>t)+2H\lambda\sqrt{e/(m-1)} .
\]

First send \(t\) to infinity with \(m\) fixed and then let \(m\) increase. This proves the shift estimate.

\needspace{4\baselineskip}\subsection{7.4. Two observations of the same size}

We prove \(p_{k}(t)\to 0\) by induction on \(k\) for the fixed A. First, for any fixed finite \(R\), write \(C_{k}(t,R)\) for the event of size \(k\) with a pair of distinct sites at distance at most \(2R\). We claim its probability tends to zero. There is no such pair for \(k=1\).

For \(k\ge 2\) choose a pair of minimum graph distance among all occupied pairs. On \(C_{k}(t,R)\) this minimum is at most a finite constant \(J\), since there are only finitely many nonzero displacements of norm at most \(2R\) and the graph is connected. A shortest path between the chosen sites has vacant interior by minimality. Move one particle along this path to annihilate the other. Conditional on the state at \(t\), if the length is \(\ell\), the probability of precisely these \(\ell\) jumps and no more in the next unit is at least

\[
 e^{-\kappa k}\frac{\alpha_1^\ell}{\ell!}.
\]

Indeed the product of specified rates is at least \(\alpha _{1}\) to the power \(\ell\), the total rate never exceeds \(\kappa k\) along the prescription, and the ordered jump times have integration volume \(1/\ell\)!. Take a positive minimum over \(1\le \ell \le J\) whenever the event is possible. For \(k>2\) this minimum times \(P(C_{k}(t,R))\) is bounded by \(p_{k-2}(t+1)\), which tends to zero by induction. For \(k=2\) use instead \(P(t<\tau \le t+1)\), where \(\tau\) is the first time of absorption at \(\varnothing\), possibly infinite. This also tends to zero. This proves the claim in the two base cases and in the inductive step.

Now fix \(L\), \(\varepsilon\) and a from Section 7.2. Choose a finite \(R\) so that a singleton image stays within its radius \(R\) box throughout [\(0,La\)] except for probability at most \(\varepsilon /k\). From any size-\(k\) set \(B\) with all separations greater than \(2R\), run the \(k\) singleton images on the same marks. By a union bound the probability that any leaves its box is at most \(\varepsilon\). On confinement the boxes are disjoint, linearity makes the actual dual the disjoint union of the images, and each image has odd size, hence at least one. To have total size \(k\) at a lag \(ja\), every image must have size one. In particular a specified first image must be a singleton. Bound its probability without conditioning on confinement. Uniformly in such \(B\) we have

\[
 {\mathbb P}(|Y_{ja}^{B}|=k)
 \le \varepsilon+b(ja)\le 2\varepsilon
 \qquad (1\le j<L).
\]

For \(k=1\) the separation condition is vacuous. The argument uses no independence between images.

At arbitrary real \(t\ge 0\) set

\[
 E_i=\{|Y_{t+ia}^A|=k\},\qquad 0\le i<L .
\]

The shift estimate with \(H=La\) gives \(P(E_{i})=p_{k}(t)+o(1)\). For \(i<j\) the Markov property at \(t+ia\) and the preceding bound give

\[
 {\mathbb P}(E_i\cap E_j)
 \le {\mathbb P}(C_k(t+ia,R))+2\varepsilon
 \le 2\varepsilon+o(1).
\]

Here \(L\), a and \(R\) are fixed as \(t\) tends to infinity. The first two inclusion-exclusion terms give

\[
 \sum_{i=0}^{L-1}{\mathbb P}(E_i)
 \le 1+\sum_{0\le i<j<L}{\mathbb P}(E_i\cap E_j).
\]

Consequently

\[
 L\limsup_{t\to\infty}p_k(t)
 \le 1+L(L-1)\varepsilon<2 .
\]

Since \(L\) was arbitrary, \(p_{k}(t)\) tends to zero. This completes the induction. It accounts for visits arising from initially larger populations, since the one-time probabilities on the left include every way of reaching size \(k\).

Summing over the finitely many positive integers up to \(K\) gives, for every finite A and each fixed finite \(K\ge 1,\)

\[
 \lim_{T\to\infty}{\mathbb P}(0<|Y_T^A|\le K)=0 .
 \tag{31}
\]

The limit is through all real times. For an empty start it is immediate. An odd start cannot die. An even start can reach \(\varnothing\) and its probability of doing so remains separate from (31).

\needspace{4\baselineskip}\section{Two tests with one common offset}

Choose \textbf{one} \(e\in N\) and use it throughout Sections 8 and 9. For a set \(B\) and configuration \(\eta\) write

\[
D_e(B,\eta)=\#\{x\in B:\eta(x)=1,\ \eta(x+e)=0\},
\qquad h_B(\eta)={\mathbb P}_\eta(I(\xi_1,B)=1)
\]

with \(h\) defined for finite tests. We prove [2, (4.1)--(4.2)] for this same \(e\).

\needspace{4\baselineskip}\subsection{8.1. Finding the oriented pair}

An initially infinite type remains infinite at all finite times almost surely. For each fixed integer horizon infinitely many of its original sites receive no rings up to that horizon, by independence and a common positive no-ring probability. Intersect over the integer horizons. In particular \(S_{0}\) holds almost surely if \(\eta\) has infinitely many zeros. For this start we prove

\[
\lim_{K\to\infty}\ \sup_{|B|\ge K}\ 
 \limsup_{t\to\infty}
 {\mathbb P}_\eta(\xi_t\ne\mathbf0,\ D_e(B,\xi_t)=0)=0.
\tag{32}
\]

It suffices to use finite \(B\), since every larger set contains a finite subset of size \(K\).

For \(\varepsilon >0\) choose \(r\) by (29) for both colors, with either bound below \(\varepsilon\). We first describe a uniform one-unit experiment that forces a one at \(x\) and a zero at \(x+e\) from a mixed \(x+B_{r}\). Use the attractive graphical construction. The neighbor graph remains connected upon deletion of any one vertex. To see this, for a path segment \(a,0,b\) through a deleted origin with distinct neighbors \(a,b\), choose \(v\in N\) different from \(- a\) and \(- b\). The detour a, \(a+v\), \(v\), \(b+v\), \(b\) avoids the origin. Loops may be erased, and translation gives the assertion for every deleted point.

Work in coordinates relative to \(x\). If a zero in \(B_{r}\) is available away from the origin protect one such zero. Otherwise the origin is the sole zero there. First copy it to a neighbor different from a chosen site already carrying a one in the mixed box. Keep that one protected. Now protect the chosen zero away from the origin while moving a one to the origin along a path avoiding it. Next protect the origin while moving that zero to \(e\) along a path avoiding the origin. A zero-length path needs no operation. Use the transmission instructions of Section 6.1, with finitely many possible paths fixed in advance. There is a finite \(F\) containing \(B_{r}\), the two targets and all these paths, and a constant \(c_{r}>0\) bounding the success probability below for every mixed input. The instructions only constrain center clocks in \(x+F\). A transmission with a known source neighbor works independently of the exterior because the chosen proposal mark is below the minimum positive rate.

In a fixed finite \(B\) greedily pick \(m\) centers with disjoint \(x+F\), so \(m\ge |B|/|F- F|\). On \(S_{1}\cap S_{0}\) the time \(\limsup\) of the probability that fewer than half their inner boxes are mixed is at most \(4\varepsilon\). Indeed each fixed center costs at most \(2\varepsilon\) in \(\limsup\) for an unmixed box on this event, and Markov'\(s\) inequality applies to the sum. The set \(B\) stays fixed through this limit.

Given the configuration at time \(t\) with at least half mixed, the chance that all their forcing instructions fail is at most \((1- c_{r})\) to the power \(m/2\). This bound conditions only on the past through \(t\). In applying it discard the future survival condition on the failure event. Finally the probability that ones are present at \(t+1\) but die later tends to zero, since nonemptiness decreases as an event to \(S_{1}\). Thus the \(\limsup\) in (32) is at most \(4\varepsilon\) plus the exponential error. Take \(K\) large and then \(\varepsilon\) small.

\needspace{4\baselineskip}\subsection{8.2. Randomizing parity}

Now use the rate-two representation, including null marks. For a deterministic configuration with \(k=D_{e}(B,\eta )\), choose at least \(k/(n+1)^{2}\) of the indicated centers with disjoint translates of \(N\cup \{0\}\), by deleting all intersecting translates after each choice. During the unit interval require exactly one ring at a chosen center, with sampled set \(D=\{e\}\), and no rings at any of its neighbors. Each of these independent events has probability

\[
 c_0=2e^{-2(n+1)}{\mathbb P}(D=\{e\})
 \ge 2e^{-2(n+1)}q/n>0.
\]

Expose the clocks and samples, and all retention coins except the coin at each successful center. Its initial one and the initial zero at its \(e\)-neighbor were unchanged before the mark. Thus the coin chooses a fair final bit. By symmetry of \(N\) all other centers which could read this changed bit have no rings, and the center itself has no later ring. Hence it changes no other final bit. On at least one success the final parity of \(B\) is fair, since the successful center belongs to \(B\). Therefore

\[
\left|h_B(\eta)-\frac12\right|
\le\frac12(1-c_0)^{k/(n+1)^2}.
\tag{33}
\]

This bound is uniform over configurations and finite \(B\). Its orientation and offset are exactly those of (32).

\needspace{4\baselineskip}\section{Fixed finite dual laws and the limit}

\needspace{4\baselineskip}\subsection{9.1. The candidate law}

Put \(r(A)=P(Y^{A}\text{ never reaches }\varnothing )\), with \(r(\varnothing )=0\). For independent fair initial spins, (5) gives odd probability \(P(Y_{t}^{A}\ne \varnothing )/2\), decreasing to \(r(A)/2\). The functions \(1- 2I(\cdot,A)\) for subsets of any finite box form its Walsh basis, including the constant for A empty. These probabilities therefore determine all finite-dimensional laws. Compactness of the product space yields weak convergence to a law \(\nu\). The symmetries of the starting law and dynamics pass to the limit. In particular \(\nu\) has density 1/2. It is stationary, since for each fixed time the expectation of a parity test is continuous in the initial state by (5) and bounded convergence over finite dual sets. Pass to the limit in the semigroup identity on these tests.

\needspace{4\baselineskip}\subsection{9.2. Truncating before the forward limit}

The following is the fixed-set argument for the implication in [2, Proposition 4.1]. Estimate (32) bounds a supremum of time limsups. A simultaneous time cutoff for all large sets would fail for a surviving finite seed, since at any given finite time the occupied set is almost surely finite and one can translate a test arbitrarily far away. We keep the test fixed throughout each forward \(\limsup\).

Fix \(\eta\) with infinitely many zeros, a nonempty finite A and \(\varepsilon >0\). Choose \(m\ge 1\) so the right side of (33) is at most \(\varepsilon\) for \(k\ge m\). Choose \(L\) by (32) so its time \(\limsup\) is at most \(\varepsilon /m\) for any individual test of size \(\ge L\). Any fixed \(B\) of size at least \(K=mL\) contains \(m\) disjoint subsets of size \(L\). If \(D_{e}(B,\xi _{s})<m\), one of them has count zero. Thus, for each such \(B,\)

\[
\limsup_{s\to\infty}
 {\mathbb P}_\eta(\xi_s\ne\mathbf0,\ D_e(B,\xi_s)<m)
 \le\varepsilon .
\tag{34}
\]

By (31) take \(T_{0}\) so for each \(T\ge T_{0}\) the law \(\mu\) of the dual from A at time \(T\) gives at most \(\varepsilon\) to sets with \(0<|B|\le K\). Fix one such \(T\). Let \(p_{s}\) be the probability from \(\eta\) of nonemptiness at \(s\). Apply the Markov property at \(s\) and (5) at \(s+1\). The empty dual contributes zero and the spin system from the empty state remains empty. Independence of the fixed-time dual gives

\[
\begin{aligned}
 Q(T)&={\mathbb P}(Y_T^A\ne\varnothing),\\
 {\mathbb E}_\eta I(\xi_{s+1+T},A)-\tfrac12 p_sQ(T)
 &=\sum_{B\ne\varnothing}\mu(B)\,a_s(B),\\
 a_s(B)&={\mathbb E}_\eta\left[{\bf1}_{\{\xi_s\ne\mathbf0\}}
 \left(h_B(\xi_s)-\tfrac12\right)\right].
\end{aligned}
\tag{35}
\]

We always have \(|a_{s}(B)|\le 1/2\). For each fixed \(|B|>K\) the \(\limsup\) of its absolute value is at most \(\varepsilon +\varepsilon /2\) by (33) on the good event and (34) on the remainder. Given \(\delta >0\) take a finite family \(\mathcal{G}\) of sets of size \(>K\) omitting at most \(\delta\) of the \(\mu\)-mass on such sets. This uses only countability and the fixed law at \(T\). Hold \(\mathcal{G}\) fixed while sending \(s\) to infinity. The small nonempty sets, omitted large sets and retained finite family in (35) give respectively

\[
\limsup_{s\to\infty}
\left|{\mathbb E}_\eta I(\xi_{s+1+T},A)-\tfrac12 p_sQ(T)\right|
\le\tfrac{\varepsilon}2+\tfrac{\delta}2+
 \tfrac{3\varepsilon}2\mu({\cal G})
\le2\varepsilon+\tfrac{\delta}2 .
\tag{36}
\]

Let \(\delta\) decrease to zero. By absorption \(p_{s}\) decreases to \(1- \beta _{0}(\eta )\). For any fixed \(T\) the shifted time \(s+1+T\) runs through an entire time tail. Hence the \(\limsup\) in \(t\) of the absolute deviation from \((1- \beta _{0}(\eta ))Q(T)/2\) is \(\le 2\varepsilon\) for every \(T\ge T_{0}\). Only now let \(T\) tend to infinity, using \(Q(T)\downarrow r(A)\), and then \(\varepsilon\) to zero. This proves

\[
 \lim_{t\to\infty}{\mathbb E}_\eta I(\xi_t,A)
   =\tfrac12(1-\beta_0(\eta))\,r(A).
\tag{37}
\]

For odd \(|A|\) the factor \(r(A)\) is one. For even \(|A|\) it is the actual survival probability. The empty test is immediate. No division by a survival probability occurs. By the Walsh basis the limit for these starts is \(\beta _{0}(\eta )\delta _{0}+(1- \beta _{0}(\eta ))\nu\).

\needspace{4\baselineskip}\subsection{9.3. Coexistence, weights and uniqueness}

Take a deterministic start with both types infinite. By the no-ring argument it hits neither trap. Its limit is therefore \(\nu\). For any \(m\ge 1\) and \(\varepsilon >0\) use (32) and the same disjoint-set argument as in (34) to choose a fixed finite \(B\) with \(\limsup\) probability of fewer than \(m\) indicated pairs at most \(\varepsilon\). Here the process is nonempty at all finite times. This cylinder event has \(\nu\)-probability at most \(\varepsilon\) by weak convergence. On its complement there are at least \(m\) distinct ones and \(m\) distinct zeros since translation by \(e\) is injective. The \(\nu\)-probability that either type has fewer than \(m\) sites anywhere is consequently zero. Intersect over \(m\) to obtain coexistence.

When zeros are initially infinite, \(\beta _{1}=0\). When only finitely many are zero, the ones are infinite and \(\beta _{0}=0\). Apply the previous convergence result to the complement in the latter case and use symmetry of \(\nu\). This yields (2), including the two constant starts. From any nonconstant configuration with one type finite and nonempty, the finite type dominates a singleton of that type by the attractive coupling and symmetry. The infinite type cannot be lost at any finite time. Hence \(\beta_{\infty}\ge s_*\) in this case and \(\beta_{\infty}=1\) when both types are infinite. Finally bounded convergence integrates (2) over any initial law. An invariant law supported on coexistence must equal \(\nu\), since all of its initial states except a null set have both types infinite. This proves Theorem 1.

\needspace{5\baselineskip}\section*{Contributions and AI disclosure}
Joshua Wicoff directed the project. OpenAI's GPT-6.3 Astra in ChatGPT generated the proposed proofs. ChatGPT and Codex assisted with the literature search, writing, revision, typesetting and independent internal AI checks. This preprint has not undergone external peer review. No formal verification or claim of priority is made.

\end{document}